\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=20mm,bottom=24mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,graphicx,xcolor,hyperref}
\definecolor{ink}{HTML}{192D3E}
\definecolor{accent}{HTML}{006A66}
\definecolor{subtle}{HTML}{475F70}
\definecolor{mist}{HTML}{EFF6F5}
\definecolor{rulegray}{HTML}{BCCDD2}
\hypersetup{pdftitle={Parallelograms and additive rigidity in the 7 by 7 by 7 no-three-in-line problem},
pdfauthor={Brian Yu},pdfsubject={Discrete geometry and additive combinatorics},pdfkeywords={no three in line, Freiman homomorphism, additive energy, OEIS A399138},
colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,bookmarksnumbered=true}
\makeatletter
\def\ps@paper{\def\@oddhead{}\let\@evenhead\@oddhead
\def\@oddfoot{\vbox{\hsize=\textwidth\color{rulegray}\hrule height .45pt\vskip 6pt
\hbox to\textwidth{\footnotesize\sffamily\color{subtle}Brian Yu\qquad Parallelograms and additive rigidity\hfil\textbf{\thepage}}}}\let\@evenfoot\@oddfoot}
\makeatother
\color{ink}
\newcommand{\band}[2]{{\sffamily\bfseries\footnotesize\color{accent}#1\hfill\color{subtle}#2\par}\vspace{1pt}{\color{accent}\hrule height .85pt}\vspace{10pt}}
\newcommand{\pg}[3]{\clearpage\pdfbookmark[1]{#1. #3}{pg#1}\band{#1\quad / \quad #2}{DISCRETE GEOMETRY}
{\fontsize{20}{23}\selectfont\bfseries #3\par}\vspace{3pt}}
\newcommand{\sh}[1]{\par\addvspace{7pt}{\sffamily\bfseries\large\color{accent}#1\par}\nobreak}
\newcommand{\capline}[1]{\par{\small\sffamily\color{subtle}#1\par}}
\newcommand{\panel}[1]{\par\smallskip\begingroup\setlength\fboxsep{9pt}\colorbox{mist}{\begin{minipage}{\dimexpr\linewidth-18pt}\setlength\parskip{3pt}#1\end{minipage}}\endgroup\par\smallskip}
\newcommand{\markend}{\unskip\nobreak\hfill\(\square\)}
\newcommand{\file}[1]{\texttt{\small\detokenize{#1}}}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\aff}{\operatorname{Aff}}
\newcommand{\dd}{\mathcal D}
\newcommand{\cit}[1]{\hyperlink{r#1}{[#1]}}
\newcommand{\bib}[3]{\par\begingroup\small\hangindent=21pt\hangafter=1\makebox[21pt][l]{\hypertarget{r#1}{\textbf{\color{accent}[#1]}}}\href{#2}{#3}\par\endgroup}
\begin{document}
\pdfbookmark[1]{1. Main results}{pg1}
\band{DISCRETE GEOMETRY\quad / \quad RESEARCH ARTICLE}{30 DECEMBER 2026}
{\raggedright\fontsize{21}{26}\selectfont\bfseries Parallelograms and additive rigidity\\
in the \(\boldsymbol{7\times7\times7}\) no-three-in-line problem\par}
\vspace{5pt}
{\large\textbf{Brian Yu}}\qquad{\sffamily\color{subtle}Independent researcher}\par
{\small\sffamily\href{https://orcid.org/0009-0006-6784-7080}{ORCID \quad 0009-0006-6784-7080}}\par
\sh{Abstract}
How many independent equalities between pair sums must a dense subset of the integer cube satisfy if no three of its points are collinear? We give a weighted count of repeated differences that forces at least 1,701 parallelograms at 74 points and 1,878 at 75. At the latter threshold, a computer-assisted argument places at least 63 points in one connected component of the parallelogram graph and gives at least 63 independent pair-sum relations over \(\Q\). For equal sums of four points, allowing repetitions, we obtain full affine rigidity. Every rational-valued function preserving these sums is the restriction of an affine function. The existence of a 75-point set remains open.

\sh{1\quad The problem and the results}
Write \(I=\{0,\ldots,6\}\) and \(G=I^3\). A set \(S\subseteq G\) is \emph{legal} if no three distinct points lie on a common real line. This includes triples with unequal gaps. Nishida \cit{1} exhibited 74 points. Our earlier computer-assisted bound \cit{2} excludes 81. We study the first undecided size in this interval. None of the arguments below uses the upper bound of 80.

A parallelogram is a four-element set with an equality \(p+q=r+s\). Write \(P(S)\) for their number. Join two points if they occur in a common parallelogram. For \(j\ge2\), let \(M_j\) have columns indexed by \(S\) and rows
\[
 \sum_{i=1}^{j}(e_{p_i}-e_{q_i}) \quad\text{whenever}\quad
 \sum_{i=1}^{j}p_i=\sum_{i=1}^{j}q_i,\qquad p_i,q_i\in S .
\]
Here \(e_p\) denotes a coordinate unit vector. Lists may contain repetitions. All ranks refer to \(\Q\) unless a different field is stated.

\panel{\textbf{Theorem 1.} Every legal 74-point set satisfies \(P(S)\ge 1{,}701\). Every legal 75-point set satisfies all of the following.
\begin{itemize}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
\item[(i)] \(P(S)\ge1{,}878\).
\item[(ii)] Some component of the parallelogram graph has at least 63 vertices.
\item[(iii)] \(\rk M_2\ge63\).
\item[(iv)] \(\ker M_4=\spn_{\Q}\{1,x,y,z\}\), so \(\rk M_4=71\).
\end{itemize}}
A large component measures how far the equations reach. Rank measures how many independent conditions they impose. The two bounds of 63 come from separate arguments. The count uses a small integer calculation. Parts (ii)--(iv) depend on larger finite computations described below and in the accompanying source archive. Section 16 determines the exact pair-sum rank of Nishida's example.

\pg{2}{ADDITIVE RELATIONS}{What a repeated difference measures}
For \(v\in\Z^3\setminus\{0\}\), put \(D_v=|\{a\in S:a+v\in S\}|\). Two distinct segments with the same directed displacement cannot have a common endpoint. Such an endpoint would be the middle of a three-term arithmetic progression. The endpoints of the two segments therefore form a parallelogram. Conversely each parallelogram has two pairs of opposite sides and each pair has two orientations. Thus
\begin{equation}\label{eq:count}
 4P(S)=\sum_{v\ne0}\binom{D_v}{2}.
\end{equation}
The sum runs over \([-6,6]^3\cap\Z^3\) with the origin removed. In particular, midpoints with half-integral coordinates are included.

\begin{center}\includegraphics[width=.95\linewidth]{relations.pdf}\end{center}
\capline{Figure 1. In A, \(p+q=r+s\) gives two pairs of equal displacements. In B, write \(u_i=e_{b_i}-e_{a_i}\). Three parallel translates give three relations, but \(u_1-u_3=(u_1-u_2)+(u_2-u_3)\).}

\sh{2.1\quad From counts to functions}
Let \(K_j=\ker_{\Q} M_j\). In the terminology of additive combinatorics, its elements are rational-valued Freiman homomorphisms of order \(j\) on \(S\). We use the linear algebra of additive relations as in Konyagin and Lev \cit{3}. For \(j=2\), cancellation or a repeated point on one side gives either a zero row or a forbidden collinear triple. The remaining rows are precisely the parallelogram relations, up to sign and duplication.

A function \(f\) belongs to \(K_2\) exactly when
\begin{equation}\label{eq:g}
 g_f(v)=f(a+v)-f(a)
\end{equation}
is independent of the occurrence of each displacement \(v\). Indeed \(b-a=d-c\) is equivalent to \(b+c=d+a\). We set \(g_f(0)=0\). Padding both sides of a sum by the same point gives
\[
 \aff(S):=\spn_{\Q}\{1,x,y,z\}\subseteq K_4\subseteq K_3\subseteq K_2 .
\]
Any plane in \(\R^3\) projects injectively onto some coordinate plane, so it contains at most 49 grid points. For \(|S|>49\), the four displayed affine functions are independent. At 75 points part (iii) leaves at most eight independent functions beyond the affine ones. Part (iv) eliminates them when the four-term equations are imposed.

\sh{2.2\quad Earlier work}
Usta \cit{4}, experiment E18, used repeated displacements and reported lower bounds of 1,305 and 1,307 for \(P\) at 75 points. The next section weights all three coordinate distances of each displacement. We then use its location in individual layers to study connectivity and rank. Figure 1B illustrates why counting parallelograms does not directly give the rank.

\pg{3}{COUNTING}{A weighted lower bound at 74 and 75}
Fix integers \(w_0,\ldots,w_6\), \(L>0\), and a bound \(h\) for every coordinate layer. For a seven-vector \(f\) of layer sizes with total \(N\), define
\[
 T(f)=\sum_{i,j=0}^6 w_{|i-j|}f_i f_j-Nw_0,\quad
 W(v)=\sum_{a=1}^3 w_{|v_a|},\quad
 \Phi(t)=\max_{j\in\Z_{\ge0}}\left(tj-L\binom j2\right).
\]
Put \(A_N(h)=\min T(f)\) over integers \(0\le f_i\le h\) with sum \(N\), and \(B=\sum_{v\ne0}\Phi(W(v))\) over the signed displacements in (1). For the three actual profiles \(f^{(a)}\), counting ordered pairs gives \(\sum_v W(v)D_v=\sum_a T(f^{(a)})\), with \(v=0\) omitted. Hence
\begin{equation}\label{eq:weight}
 4LP(S)\ \ge\ \sum_{v\ne0}\big(W(v)D_v-\Phi(W(v))\big)
 \ \ge\ 3A_N(h)-B .
\end{equation}
This works for every legal \(S\). The maximizing \(j\) in \(\Phi\) may be taken as \(\max(0,\lceil t/L\rceil)\) by successive differences. Each layer has at most 14 points since it consists of seven parallel lines.

\begin{center}\small
\begin{tabular}{@{}clrrrr@{}}\toprule
 \(h\)& \(w\) from distance 0 to 6 &\(L\)&\(A_{75}(h)\)&\(B\)&\(P\) at least\\\midrule
14 & \(18,12,6,3,1,0,-6\)&6&35,612&61,776&1,878\\
13 & \(180,124,60,37,12,4,-65\)&62&376,346&641,948&1,965\\
12 & \(128,104,56,32,19,-16,-64\)&48&304,896&511,932&2,098\\
11 & \(31,28,19,10,4,-8,-23\)&12&84,468&141,282&2,336\\\bottomrule
\end{tabular}
\end{center}
\capline{Table 1. Lower bounds at 75 points. Each row assumes the stated cap along all three axes. The first row has no extra hypothesis.}

\textbf{Finite calculation.} Start with total 75 and seven unfilled entries. With \(m\) entries left and residual total \(r\), try each next value from \(\max(0,r-(m-1)h)\) to \(\min(h,r)\). Take the least \(T\) at the leaves. For the first row a minimizer is \((14,12,7,9,7,12,14)\). Sum \(\Phi\) over \(13^3-1\) vectors. Using the first row in (3) gives \(P\ge3755/2\) before rounding. This proves (i). The four rows are recorded in \file{para75/bounds.log}.

\sh{3.1\quad A consequence below the threshold}
Use the first row. For any profile with \(N\le74\), pick a least entry \(f_i\le10\). Raising it by one changes \(T\) by \(2\sum_j w_{|i-j|}f_j\). At most 28 points occur at distance one and at most 28 at distance two. All other positive distances have weight at most 3. Thus
\[
 \sum_j w_{|i-j|}f_j
 \le 3N+15\cdot10+9\cdot28+3\cdot28\le708.
\]
This step changes only an integer profile. It makes no assumption that a legal set can be extended. Repeating up to 75 gives \(A_N(14)\ge35{,}612-1{,}416(75-N)\). By (3) and integrality,
\[
 \boxed{P(S)\ge1{,}878-177(75-N)\qquad(N\le75).}
\]
At \(N=74\) this gives 1,701, as claimed. Nishida's example has 2,877 parallelograms according to the archived count in \file{rank75/audit.log}.\markend

\pg{4}{CONNECTIVITY}{A component with at least 63 points}
In Sections 4--15 assume that \(S\) is legal and \(|S|=75\). Suppose \(S=A\sqcup B\) is a partition into unions of components, with \(m=|B|\le37\). Identify a nonzero difference with its negative and retain its length. The \(m(75-m)\) cross pairs all use distinct differences. These and the two internal difference sets are pairwise disjoint. A repetition across classes would give a crossing parallelogram by Section 2. There are only \((13^3-1)/2=1{,}098\) differences, which excludes \(20\le m\le37\).

\sh{4.1\quad A difference bound in the plane}
For legal planar sets \(X,Y\) of sizes \(u,v\), counting signs separately gives
\[
 |X-Y|\ge L(u,v):=\min\{uv,\max(0,\lceil3(u+v)/2\rceil-3)\}.
\]
If a difference repeats, both sets have a segment parallel to the same line. Group each set into lines in that direction. Let \(r,s\) count the occupied lines and \(r',s'\) the lines with two points. Then \(u=r+r'\), \(v=s+s'\), and \(r',s'\ge1\). Project perpendicular to the lines. Sets of \(a,b\) real numbers give at least \(a+b-1\) differences, by increasing the first entry and then decreasing the second. Applying this both across and along lines, the numbers of projected differences with at least one, two and three lifts are bounded below respectively by
\[
 r+s-1,\qquad\max(r'+s-1,r+s'-1),\qquad r'+s'-1.
\]
Add these bounds and replace the maximum by the mean. If no difference repeats, \(|X-Y|=uv\). This proves the assertion including empty sets.

\sh{4.2\quad The finite check}
Let \(a_i,b_i\) count the points of \(A,B\) at height \(i\), and \(C_d=\sum_{|i-j|=d}a_i b_j\). A positive height difference fixes orientation. At height difference zero signs are identified. Disjointness gives
\[
\begin{aligned}
 C_d+\max_i L(a_i,a_{i+d})+\max_i L(b_i,b_{i+d})&\le169 &&(1\le d\le6),\\
 C_0+\max_i \ell(a_i)+\max_i\ell(b_i)&\le84 .
\end{aligned}
\]
Here \(\ell(0),\ldots,\ell(14)=(0,0,1,2,4,5,9,12,13,21,22,26,27,31,32)\) are lower bounds for unsigned planar differences. The first six follow from the planar bound. For the rest, \file{link75/local.cpp} lists legal layers row by row, choosing at most two points per row and deleting sites on lines through earlier pairs. It also records which \(b_i\) can be sums of component sizes inside that layer.

Write \(T_k\) for the sum of the \(k\) largest \(b_i\). Two axes' choices share at most \(2k^2\) points. Thus at most one axis violates \(2T_k\le m+2k^2\) for each \(k\). Some axis passes both \(k=1,2\). On that axis \file{components.cpp} tries \(b\) up to reversal, then \(a_i\le14-b_i\) with the required totals and local splits. Partial costs only increase. No profile passes for \(13\le m\le19\).

For example, a 14-point layer has no nontrivial split in \file{local.log}. A 13-point layer allows minority sizes only 0, 1 and 2. The program applies these restrictions to both sides of the partition before testing the displacement bounds.

If every component had size at most 62, either one component or its complement would have size 13 to 37, or all sizes would be at most 12. In the last case add components until first reaching 13, obtaining at most 24. Both alternatives contradict the exclusions. This proves (ii).\markend

\pg{5}{PAIR SUMS}{The dimension contributed by one layer}
Set \(K=K_2\). For a coordinate \(t\), let \(b_t\) be the dimension of the space of functions in \(K\) depending only on \(t\), counted on occupied levels. Since \(|S|>49\), we have \(b_t\ge2\). For a horizontal layer \(A\) let \(\dd(A)\) be its unsigned nonzero planar differences. Fix one orientation for each type. Let \(V_A\subseteq K^*\) be the span of the functionals \(f\mapsto g_f(v)\) for \(v\in\dd(A)\).

With \(z\) as height, the common kernel of all horizontal differences consists exactly of the functions depending only on \(z\). Consequently
\begin{equation}\label{eq:axis}
 \dim K=b_z+\dim\sum_A V_A,\qquad
 \left|\bigcup_A\dd(A)\right|\le(13^2-1)/2=84 .
\end{equation}
Suppose some layers have already been selected. Write \(W\) for the sum of their spaces and \(D\) for the union of their difference sets. Adding a layer \(A\) increases the dimension by
\[
 k_A(W)=\dim V_A-\dim(V_A\cap W).
\]
This gain cannot increase as \(W\) grows. An empty layer contributes zero dimensions and zero new differences. For \(A\ne\varnothing\), let \(U=\{f\in K:\lambda(f)=0\text{ for all }\lambda\in W\}\). Evaluation at each \(p\in A\) gives a label \(v_p\in U^*\). The affine dimension of these labels equals \(k_A(W)\), since their differences span the restriction of \(V_A\) to \(U\).

\sh{5.1\quad A bound independent of the grid size}
\textbf{Lemma 2.} If \(A\) has \(n\) points and adds \(k\) dimensions, it uses at least \(\lceil nk/2\rceil\) differences outside \(D\).

\emph{Proof.} The empty case is immediate. For \(n>0\), extend scalars to \(\R\), restrict \(U\) to \(A\), and subtract the mean of each restriction. Choose an orthonormal basis \(h_1,\ldots,h_k\) of this centered space. For each \(h\) in the basis,
\[
 \sum_{\{p,q\}\subset A}(h(p)-h(q))^2=n\sum_{p\in A}h(p)^2-\Big(\sum_{p\in A}h(p)\Big)^2=n .
\]
A difference \(v\) occurs along \(m\) disjoint segments. Put \(u_v=\sum_{p,p+v\in A}(e_{p+v}-e_p)\), so \(\|u_v\|^2=2m\). Each \(h_i\) has the same increment at all these occurrences. Their total contribution over the basis equals
\[
 \frac{1}{m}\sum_{i=1}^{k}\langle h_i,u_v\rangle^2\le \frac{\|u_v\|^2}{m}=2.
\]
Old differences contribute zero. The total is \(nk\), proving the lemma.\markend

\sh{5.2\quad The rank argument}
Sections 6 and 7 establish that one can choose \(z\) with \(b_z=2\). If \(\rk M_2\le62\), then \(\dim K\ge13\), so (4) requires at least 11 dimensions from 84 difference types. Sections 8--12 refine Lemma 2 and exclude all ways to meet that requirement.

There is also a simple link to Section 4. The indicator of each component belongs to \(K\), because both sides of every parallelogram equation lie in one component. These indicators are independent. Thus (iii) bounds the number of components by 12, while (ii) controls the size of the largest one.

\pg{6}{COORDINATE FUNCTIONS}{Finding an axis with only affine functions}
\textbf{Lemma 3 (computer-assisted).} For every legal 75-point set,
\(\min(b_x,b_y,b_z)=2\).

Suppose all three dimensions are at least three. Integer linear equations have rank over \(\F_2\) at most their rational rank, since a nonzero minor modulo two is nonzero over \(\Q\). Write the equal-increment equations for one coordinate on all seven levels, leaving unused values free. The constant and the coordinate modulo two can normalize the values at 0 and 1 to zero. At least one of the \(2^5-1=31\) nonzero normalized binary functions must survive on each axis. The tests below keep this necessary condition separately on each axis. A binary solution need not lift to a rational one.

\sh{6.1\quad An axis of maximum layer size 11}
Take it as \(z\). The layer sizes are six 11s and a 9, or five 11s and two 10s. Choose a non-affine \(F(z)\in K\). If \(F(i-d)+F(i+d)\ne2F(i)\), the planar layers \(A,B,C\) at these successive heights satisfy
\[
                    (A+C)\cap(B+B)=\varnothing.
\]
An intersection would impose the missing equality on \(F\). In all sums, repeated terms are allowed.

First let the middle layer have size 11. Generate its legal masks up to square symmetry. Keep both horizontal coordinate tests and extend the outer layers by excluding pairs whose sum belongs to \(B+B\). For endpoints of sizes 11 and 10 one may prefilter using 11 and 9 by deleting a point, then restore the original sizes for the actual test. Reversal permits one ordering of the ends. There are \(5+3+1=9\) placements.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
 End sizes & Middle masks & Triples & Placements & Completions\\\midrule
 \(11,11\)&123&16,616&149,544&0\\
 \(11,10\)&1,511&268,695&2,418,255&0\\
 \(11,9\)&1,511&1,404,262&12,638,358&0\\
 \(10,10\)&1,297&1,230,088&11,070,792&0\\\bottomrule
\end{tabular}
\end{center}
\capline{Table 2. A change of slope at an 11-point layer. The endpoint recursion and completion records are in \file{rank75/curvature} and \file{rank75/height}.}
For each placement, delete sites collinear with fixed pairs or leaving an axis with no binary candidate. Fill remaining layers recursively with the required counts, bounding each row and column by two. All 26,276,949 placements fail.

Otherwise impose all equalities centered at 11-point layers. Rational elimination leaves only the affine functions except for two 10-point heights at \((2,3),(2,4),(3,4)\). Up to reflection, scaling and affine terms, the extra functions are \((0,0,0,1,2,3,4)\) and \((0,0,0,1,2,2,2)\), respectively for the first two cases. Use the triples of heights \((0,2,4)\) and \((1,2,3)\). The same disjointness test with a 10-point middle and these fixed functions leaves no extension in 558,027 height checks (\file{pivot/a3-summary.log}).

\pg{7}{COORDINATE FUNCTIONS}{Intersecting large coordinate layers}
Continue the contradiction in Lemma 3. We may now assume that each axis has a layer of size at least 12. A fixed layer specifies its vacant sites as well as its points. Two intersecting layers must agree on all seven sites of their intersection.

\sh{7.1\quad A common completion test}
Given a partial union \(T\), remove any free site that creates a collinear triple or empties a coordinate's list of binary functions. Each line through \(p,q\) is traversed in both directions with primitive step \((q-p)/\gcd(|q_1-p_1|,|q_2-p_2|,|q_3-p_3|)\). Bound a section by summing the available counts, clipped to two in each row, and doing the same for columns. Include fixed occupied sites. Take the smaller bound, also respecting the chosen layer maximum.

On the remaining sites put an edge between \(p,q\) only if they can coexist with the fixed points under the tested line and increment equations. In particular, each axis must admit a common candidate function for both sites, including any tested identities \(p-q=u-v\) or \(p+q=u+v\) with \(u,v\in T\). A completion requires a clique of size \(75-|T|\). Color classes containing no edge each supply at most one vertex. Branch on including a vertex, restricting to its neighbors, or omitting it. A stricter pass also removes sites collinear with newly chosen pairs. Resource limits retain the case for further checking.

\sh{7.2\quad A 14-point layer}
A full layer uses all seven values of both planar coordinates. Of 132 oriented masks, 20 pass both binary tests. For each of the five symmetry representatives, rational elimination on either planar coordinate, after subtracting affine terms, gives the one-dimensional space generated by
\[
                   L(t)=\lfloor(t+1)/3\rfloor,\quad t=0,\ldots,6 .
\]
Reflection sends \(L\) to \(2-L\). Both planar coordinates occur at every level, so restriction to the full layer is injective on each corresponding coordinate space. Each global space has dimension at least three by assumption, so each restriction fills the three-dimensional local space. Thus \(L(x),L(y)\in K\). Hence \(5L(x)+L(y)\) must also preserve equal increments.

Pair the full \(xy\) layer with a \(yz\) layer of size at least 12. First require both binary coordinate tests and equal increments of \(L(y)\) on the latter. Among these pairs, 234,789 placements agree on the intersection. The first graph test leaves 46, including 38 that reached the call limit. The unrestricted check closes all 46 (\file{height/tower-end.log}).

\sh{7.3\quad The remaining maxima}
Take a largest \(xy\) layer as a square symmetry representative and reflect its height into \(0,\ldots,3\). Take a largest perpendicular layer in each remaining direction as needed. All orientations of the other layers are allowed. With a 13-point layer, the \(13,13\) test closes directly. For \(13,12\) the first pass leaves 760 pairs, then 41. Inserting the third layer leaves zero cases after capacity tests.

When all maxima are 12, choose a first layer with the least representative among all maximum layers, retaining ties. The 14 batches in \file{cross/summary.log} record 377,071,625 third-layer trials. Of these, 98,102 reach the final graph test. None passes or times out. This exhausts the possibilities under the assumption that all \(b_t\ge3\), proving Lemma 3.\markend

\pg{8}{PAIR SUMS}{Lower bounds for new differences}
Choose \(z\) by Lemma 3 and suppose \(\dim K\ge13\). For a layer of size \(n\) adding \(k\) dimensions, let \(C(n,k)\) be a lower bound on \(|\dd(A)\setminus D|\). The dependence on the size of an already selected largest layer is suppressed. Set \(C(n,0)=0\). We describe the refinements to Lemma 2 used by the finite check.

\sh{8.1\quad Classes of equal labels}
For \(k>0\), group the labels of Section 5 by equality. Let the class sizes be \(p_1\ge\cdots\ge p_s\), where \(s\ge k+1\). Distinct classes of sizes \(a,b\) contribute at least \(a+b-1\) new differences by projection onto a generic real line. Fixing the sign of the label difference fixes the orientation, so no two of these signed differences are negatives. Distinct label differences up to sign use disjoint physical differences.

Order the labels by a generic linear functional. Counting from the least label gives at least \(n-1\) types. Extend the two most frequent labels to an affine basis. All pair differences within this basis are distinct up to sign. If \(B\) is \(p_1+p_2\) plus the \(k-1\) smallest remaining sizes, this gives at least \(kB-\binom{k+1}2\) types.

For a class of size \(p_i\), sort the other sizes as \(c_1\ge\cdots\ge c_{s-1}\). Differences from that label span dimension \(k\), and at most two targets give the same unsigned label difference. Counting only the larger target in each group yields the lower bound
\[
 p_i\max\{k,\lfloor s/2\rfloor\}+\sum_{j=1,3,5,\ldots}^{s-1}(c_j-1).
\]
Take the strongest applicable bound for a partition, then minimize over the possible partitions.

\sh{8.2\quad Local equations and their support}
On a nonempty layer fix one value at zero and impose equal increments for repeated differences. The binary solution space has dimension \(f\). Recording one increment per type embeds it in \(\F_2^{|\dd(A)|}\). If we set the increments on \(D\) to zero, rational solutions still have dimension at least \(k\), so binary solutions contain a \(k\)-dimensional subspace. The union of its nonzero coordinates consists entirely of new types.

Each active coordinate occurs in exactly \(2^{k-1}\) of the subspace vectors. Thus the sum of the \(2^k-1\) smallest nonzero codeword weights in the full space, divided by \(2^{k-1}\) and rounded up, is a lower bound. Alternatively, at most \(2^{f-k}-1\) distinct nonzero coordinate functionals vanish on the subspace. Discarding that many of the largest multiplicities from the nonzero functionals gives another bound. For small \(f\), \file{spectrum/support.cpp} also inspects subspaces by pivot bases. These bounds are valid even if no binary basis is a reduction of a chosen rational basis.

\sh{8.3\quad Generating the planar tables}
Encode \((x,y)\) by bit \(7x+y\). In each row choose zero, one or two available sites, removing from later rows every site collinear with a chosen pair. This lists each legal mask once since its row choices are unique. For sizes at least 11, \file{increment/all.cpp} stops whenever the current count plus twice the remaining row count falls below 11. It records the mask, two one-coordinate nullities, the dimension after fixing one value, and the number of types. The four mask counts are in Table 4. Smaller masks are generated separately as needed.

\pg{9}{PAIR SUMS}{Ordering the layers without knowing the set}
\sh{9.1\quad Cost of a shared displacement}
Let \(q\) be the dimension spanned by old differences occurring in the new layer, truncated at two. The layer alone must support dimension at least \(k+q\). If \(q=0\) there is no shared type. If \(q=1\) all shared types are parallel, by evaluating on the two planar coordinates, and they use disjoint segments. In all cases endpoints of an old difference have equal labels. Hence the number of old types in the layer is at most
\[
 \min\left\{\sum_i\binom{p_i}{2},\,c_q\right\},\qquad
             (c_0,c_1,c_2)=(0,\lfloor n/2\rfloor,\infty).
\]
Subtract this from the minimum total type count for a layer supporting \(k+q\) dimensions. The table \file{universal/dual.txt} groups legal layers by size and binary dimensions. Below six points one may use Lemma 2. The code minimizes over the permitted \(q\) and combines the result with Section 8.

The pair tables in \file{overlap} force \(q=2\) for two layers of size at least 11, or for sizes at least 9 and 12, respectively. They also force \(q\ge1\) when the sizes sum to at least 20, except for \((8,12)\). To test this, fix one mask up to symmetry, index the second masks by their difference sets, and test intersections empty or contained in one direction. For the exceptional pairs \((8,12),(7,12),(7,13),(6,13),(6,14)\), when \(q<2\), the binary dimensions on the smaller layer after fixing one value and setting shared increments to zero are at most \(4,5,3,4,4\), respectively. These restrictions use the first large layer only.

\sh{9.2\quad A necessary order}
After an initial selection, assign priority \(w(n,1)=502+n\), and \(w(n,k)=2000+n+2k\) for \(k\ge2\). In a hypothetical completion choose a remaining positive gain of largest priority. Gains never increase, so subsequent priorities can be bounded by this one. Let
\[
 F(J,m,\lambda)=\min\left\{\sum_{i\in J}C(n_i,u_i):
 \ \sum_{i\in J}u_i\ge m,\quad u_i=0\ \text{or}\ w(n_i,u_i)\le\lambda\right\},
\]
where \(0\le u_i\le\max(0,n_i-1)\) are integers. An infeasible minimum is infinite. If \(r\ge\dim W\) and the chosen layer has size \(n\) and gain \(k\), with \(J\) left after it, necessarily
\begin{equation}\label{eq:order}
        |D|+C(n,k)+F(J,11-r-k,w(n,k))\le84 .
\end{equation}
Each type is charged only when first used. Once a layer is fixed, replace the first two terms by the actual size of the enlarged union and \(r+k\) by any sharper bound on the new dimension.

For each possible size, let \(k_0\) be the least positive gain allowed by (5) and the current priority limit. Skip a size only if it admits no such gain. The next section describes how to test a layer with this lower bound.

\textbf{Why one upper bound suffices.} Write \(r'\) for the joint dimension bound from binary elimination. If a continuation has true gain \(k_*\), any upper bound \(k\ge k_*\) weakens both restrictions. The dimension bound \(\min(r+k,r')\) cannot decrease, and neither can the priority limit \(w(n,k)\). Thus \file{relay/joined.hpp} can pass the largest surviving gain to the next step. This uses no monotonicity of \(C(n,k)\). The ordering rule may restart after a fixed prefix.

\pg{10}{PAIR SUMS}{Representative points and fixed heights}
\sh{10.1\quad Choosing representatives}
For a gain of at least \(k_0\), scan the occupied sites of the layer in increasing order, taking the first \(k_0+1\) affinely independent labels by the greedy rule. Take the first site, then each site whose label lies outside the affine span of the preceding representatives. No pair of representatives uses an old difference. Their pair differences are distinct up to sign, since a repetition would give an affine dependence.

The program tries all choices satisfying these necessary tests. For each choice it removes earlier sites forced to have the label of a later representative. Such a site would have been chosen first. It also removes sites on a line through two representatives. An old difference forces equal labels. A difference between representatives fixes the corresponding label increment. These rules can force labels on further sites, and conflicting forced values exclude a site. An undetermined label alone never excludes a site.

\sh{10.2\quad The restriction to fixed layers}
Suppose \(T\) is the union of the chosen layers at assigned heights, including at least two occupied heights. Let \(U_T=\{f\in K:f|_T=0\}\). Labels now mean evaluation on \(U_T\). They vanish on \(S\cap(T+T-T)\), and two labels coincide if their points differ by an element of \(T-T\). If \(a_j\) bounds the affine dimension of the labels on remaining layer \(j\), then
\[
              \dim K\le\dim K_2(T)+\sum_j a_j .
\]
The image of restriction to \(T\) lies in \(K_2(T)\). On its kernel the within-layer increments determine the function. Indeed a function constant on each layer is affine in height by \(b_z=2\), and here it vanishes at two heights. The code also uses the sum of the linear dimensions of the remaining labels as an upper bound on \(\dim U_T\).

\sh{10.3\quad When the affine bound drops by one}
In a remaining layer let \(F\) be the sites still available, \(Z=F\cap(T+T-T)\) and \(O=F\setminus Z\). Join sites differing by an old horizontal difference. Each clique has a single label on its occupied sites. A cover of \(O\) by cliques thus bounds the number of distinct labels there. Starting with this bound capped at 14, \file{packing/kernel.hpp} tests successively smaller sets of representatives in \(O\). Require distinct new pair differences up to sign. Delete other sites collinear with two representatives, sites joined to two representatives, and sites in \(Z\) joined to one. Including the representatives, row and column capacities must each allow the minimum required size.

Let \(r\) be the largest passing count, or zero if none passes. Linearly independent labels are nonzero, distinct and affinely independent. Their representatives therefore lie in \(O\) and pass all tests, so the linear dimension is at most \(r\). Suppose \(r>0\). If no site of \(Z\) is used, every affinely independent set also passes, even if a label in \(O\) vanishes. Its size is at most \(r\), giving affine dimension at most \(r-1\). If a site of \(Z\) is used, its zero label makes the affine and linear dimensions equal. Any linearly independent set must then leave this site available. If no passing set of size \(r\) does so, the affine bound is again \(r-1\). Only the affine bound is reduced.

\pg{11}{PAIR SUMS}{Four exclusions from the cost tables}
A profile records the seven layer sizes in nonincreasing order. For a maximum of at most \(h\), subtract each size from \(h\). The resulting partitions of \(7h-75\) fit in a \(7\) by \(h\) rectangle. Their number is
\[
      [u^{7h-75}]\prod_{i=1}^{7}\frac{1-u^{h+i}}{1-u^i}.
\]
Indeed, the generating polynomial for an \(a\) by \(h\) rectangle satisfies
\(G_{a,h}=G_{a,h-1}+u^h G_{a-1,h}\), according as a part equal to \(h\) is absent or present. The product with seven replaced by \(a\) satisfies the same recurrence and boundary values \(G_{0,h}=G_{a,0}=1\). At \(h=11,12,13,14\) the cumulative counts are \(2,28,160,554\).

\begin{center}\small
\begin{tabular}{@{}crrlr@{}}\toprule
Maximum & Initial & Retained & Final record in \file{rank75/} & Open\\\midrule
11&2&2&\file{pivot/summary.log}&0\\
12&26&26&\file{relay/results/summary.log}&0\\
13&132&130&\file{relay/results/summary.log}&0\\
14&394&392&\file{transfer/result.log}&0\\\midrule
Total&554&550&&0\\\bottomrule
\end{tabular}
\end{center}
\capline{Table 3. The axis chosen by Lemma 3 has \(b_z=2\). The retained counts are in \file{pivot/remaining.log}. Section 12 accounts for the final column.}

\sh{11.1\quad Combining costs}
For each possible first size take the minimum total number of differences for each dimension. For subsequent layers combine lower bounds by
\[
 c_{\rm new}(d)=\min_{0\le k\le d}\big\{c_{\rm old}(d-k)+C(n,k)\big\}.
\]
An unavailable gain costs infinity. If the first layer is smaller than a largest one, take a largest one second, applying the pair restrictions before using the usual costs. Every starting size must allow some total dimension of at least 11 at cost at most 84. See \file{increment/choices.py} and \file{spectrum/exact.py}.

\sh{11.2\quad The four profiles removed}
Six layers of size at least 12 and one of size at most one give exactly four profiles. After subtracting 12 from the six sizes, the excess is 3 or 2, with each part at most 2.
\[
\begin{array}{ll}
 (13,13,13,12,12,12,0) & (13,13,12,12,12,12,1)\\
 (14,13,12,12,12,12,0) & (14,12,12,12,12,12,1)
\end{array}
\]
Take a largest layer first. Its gain \(r\) is at least two by the planar coordinates. For \(r=2,3,4,5,6\), \file{universal/dual.txt} gives respective lower bounds \(31,31,34,40,55\) on its cost, and excludes larger gains. The last layer of size zero or one adds nothing. For the other five, \file{pivot/steps.txt} gives \(C(n,k)\ge7k\), strengthened to \(7k+3\) for \(k\notin\{0,4\}\). Their gains must sum to at least \(m=11-r\). If \(4\nmid m\), equality requires a strengthened term, and exceeding \(m\) already costs at least \(7m+7\). Including the first layer gives \(97,87,86,85,93\). All exceed 84. This accounts for the four exclusions in Table 3.

\pg{12}{PAIR SUMS}{Excluding nullity thirteen}
For each of the 550 remaining profiles the computation assumes \(\dim K\ge13\). A layer mask is the integer encoding in Section 8.3. Its representative is the least mask among the eight square symmetries. Choosing the least representative among all largest layers and applying its symmetry to the entire set leaves every other largest mask at least as large. Ties remain admissible.

\sh{12.1\quad Maximum 11}
Every largest layer must pass the initial tests as a first layer. If the remaining dimension cannot be obtained within budget using only gains zero and one, some layer must now add at least two dimensions. Try all eligible sizes and three affinely independent labels. With two 10s this reduces the first representatives from 151,507 to 1,741. With one 9 it reduces them from 133,257 to 4,327. Starting with the least representative, place the other 11-point masks in nondecreasing order. Assign actual heights up to reflection and apply the line and dimension bounds. Neither profile survives.

\sh{12.2\quad Maxima 12 and 13}
For a prefix of maximum layers, every one of their representatives must have survived the first test. Take the least first and allow all orientations of the rest. After assigning heights to the fixed layers, order the free heights by the number of available sites. If \(s\) smaller layers remain, at least one of the first \(s+1\) heights must carry a maximum layer. This permits choosing that layer next whenever the remaining maximum layers are interchangeable.

Of the 156 profiles, 48 close under the priority test that stops at possible unit gains. Of these, 28 are also handled by another route. Counting once gives 20 by this test, 43 by resolving unit gains, 55 by fixing a prefix, and 38 by size order. For \((13,12,12,12,12,9,5)\), a capped run stopped after 847 first masks. The replacement \file{relay/results/j1312c.log} covers all 1,414, with 684,114 second-layer visits and no unresolved case.

\sh{12.3\quad Maximum 14}
Fix a first layer \(A\) of gain \(r\). For a later layer \(B\) of gain \(k\), binary elimination on both layers, identifying common increments and removing two constants, gives an upper bound on \(\dim(V_A+V_B)\), hence on \(r+k\). Separately, setting shared increments to zero on \(B\) and removing one constant bounds \(k\) itself. Both bounds remain necessary with intervening layers, since the gain of \(B\) can only decrease.

If \(B\) comes second, charge \(|\dd(B)\setminus\dd(A)|\). Later, some of these types may have been used already. Instead, in the binary space just described, a \(k\)-dimensional subspace exists with zero increments on every earlier type. Its support is bounded below by the multiplicity argument of Section 8.2. The two cost tables in \file{transfer/fixed.cpp} keep these charges separate.

For \(b_z=2\), the recorded counts fall from 392 to 364, 269 and 251 after the cost and pair tests. Of these 251, 13 went to a final pass allowing smaller layers. Eleven reached a small-layer mask test. Two closed earlier in that pass. None remains (\file{transfer/tail.log}). This proves \(\dim K\le12\), hence (iii).\markend

\pg{13}{FOUR-TERM SUMS}{Propagating affine restrictions}
We now give a separate argument for part (iv). It uses neither Lemma 3 nor the rank computation in Table 3. Fix \(f\in K_4\). Write \(D(A)=A-A\) for the \emph{signed} planar difference set of a layer, including zero. A layer will be called large when it has at least 11 points. Each coordinate orientation has a large layer since \(75>7\cdot10\).

If \(d,e\) are differences of points of \(S\), then
\[
                      H_f(d+e)=g_f(d)+g_f(e)
\]
is well defined. Indeed two representations of the same vector, after moving negative terms to the other side, give four points on each side. The same reasoning compares one difference with a sum of three.

\sh{13.1\quad From one large layer to an axis}
Suppose \(f\) is affine on a large \(xy\) layer \(A\). Subtract a global affine function agreeing with it there. For \(p,q\) in a common parallel layer the resulting values agree whenever the planar difference \(p-q\) belongs to \(D(A)+D(A)+D(A)\). The three differences on \(A\) have zero increments.

The planar calculation in \file{four/theorem.cpp} tests all vectors in \([-6,6]^2\cap\Z^2\) for membership in this triple sumset. There are three exceptions up to square symmetry, all of size 11. With mask \(\sum_{(x,y)\in A}2^{7x+y}\), the record is
\begin{center}\small
\begin{tabular}{@{}rl@{}}\toprule
Representative mask & Missing differences\\\midrule
18837998149906 & All satisfy \(x-y\equiv0\pmod4\)\\
56075370889624 & One opposite pair\\
46729517859496 & One opposite pair\\\bottomrule
\end{tabular}
\end{center}
For a single opposite pair each vertex has at most two missing neighbors, so any layer of size at least nine is connected by the available differences. In the first case, vertices in different residue classes are linked. Within one residue class there are at most four diagonals, each with at most two points. Nine points must use two classes. The same argument applies in the transformed coordinates.

The subtracted function is therefore constant on every large parallel layer. Apply the argument again from a largest one. If this too is exceptional, every layer has at least \(75-6\cdot11=9\) points. Otherwise every difference is covered. We conclude that the original \(f\) is affine plus a function of \(z\).

\sh{13.2\quad Two axes suffice}
If two axes have an affine large layer, subtract the two representations to get \(F(x)+G(y)+cz=0\) on \(S\), renaming coordinates. Some \((x,y)\) occurs twice, forcing \(c=0\). At least 38 distinct pairs occur. Their bipartite graph on the used values is connected. A split with edges on both sides would give at most \(rs+(7-r)(7-s)\le37\) edges for \(1\le r,s\le6\), assigning unused vertices arbitrarily. Thus \(F,G\) are constant on the used levels and \(f\) is affine.

\pg{14}{FOUR-TERM SUMS}{Classifying the non-affine layers}
Suppose \(f\) is non-affine on \(S\). By Section 13, in at least two of the three orientations every large layer is non-affine. This places severe restrictions on the layer masks and their mutual orientations.

\sh{14.1\quad The planar calculation}
For each legal planar mask \(A\), use a variable for each point. Equate increments on equal signed differences, then equate the sums of increments for each repeated sum of two differences. These are four-term relations after padding if needed. Conversely an equality of two four-term sums can be rearranged into such an equality of differences. Reducing the integer equations modulo two gives an upper bound on the rational nullity.

\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}\toprule
Size & Oriented masks & Representatives & Nullity 3 & Nullity 4\\\midrule
11&4,399,596&550,366&548,281&2,085\\
12&471,860&59,287&59,020&267\\
13&15,532&1,954&1,929&25\\
14&132&22&19&3\\\midrule
Total&4,887,120&611,629&609,249&2,380\\\bottomrule
\end{tabular}
\end{center}
\capline{Table 4. The last two columns count representatives. The integer functions described below establish equality for all 2,380 exceptional representatives.}

Affine functions on a large legal layer have dimension three because any three points are noncollinear. For each representative with binary nullity four, \file{linear4/lifts.txt} supplies an integer function \(h_A\) zero on the first three sites, nonzero somewhere else. Checking increments and all their two-term sums over the integers proves \(h_A\in K_4(A)\). Thus it is non-affine and every non-affine restriction has the form
\[
               f|_A=\lambda_A h_A+\text{an affine function},\qquad \lambda_A\ne0 .
\]
Elimination modulo 101 provided candidates. Only the integer check is needed for the lower bound. Transporting each function with its mask under square symmetries gives all 18,824 oriented masks. The three zero values refer to the representative.

\sh{14.2\quad Matching two layers}
For an in-plane unit axis vector \(e\), record the lengths \(j\in\{1,\ldots,12\}\) with \(je\in D(A)+D(A)\), and put \(s_A(j)=H_{h_A}(je)\). Any global function satisfies
\[
                  H_f(je)=\lambda_A s_A(j)+\mu_{A,e}j.
\]
On lengths common to two layers sharing this direction, fix one common length \(k\). The two lists \(k s_A(j)-j s_A(k)\) and \(k s_B(j)-j s_B(k)\) must be proportional by a nonzero factor. Both may vanish. With no common length impose no test. Subtract the linear term on the common domain each time. Normalizing integer values by their gcd and sign gives 271 types on the original domains. Reflecting the axis changes the sign of its list, preserving proportionality. Exchanging the axes exchanges the lists. Every global solution passes these pairwise tests.

\pg{15}{FOUR-TERM SUMS}{Eliminating the two remaining cases}
\sh{15.1\quad Exactly one orientation has an affine large layer}
Subtracting an affine function, take \(f=F(z)\). Each large \(xy\) layer \(B\) has zero horizontal increments. In either horizontal direction its set of available lengths must therefore meet the test in Section 14 with zero list against at least one non-affine perpendicular layer.

The catalogue gives 169 length sets for one direction. Only 13 allow an exceptional list that is linear on the common lengths. Testing both directions leaves 912 oriented masks, each of size 11. Direct integer addition on each mask gives
\[
          \{(x,y)\in\Z^2:|x|+|y|\le6\}\subseteq D(B)+D(B).
\]
Every horizontal layer now has at least nine points. Two such layers have points at planar Manhattan distance at most three. For this last finite fact, \file{near.cpp} builds a legal nine-point first mask, deleting from the second all sites within distance three of each choice. A row or column capacity below nine rules out that branch. No pair survives (\file{near.log}).

For three successive heights \(i-1,i,i+1\), choose close pairs \(u,v\) and \(v',w\) across the two gaps. Then \((u-v)+(w-v')\) is horizontal of Manhattan length at most six. A large horizontal layer therefore represents it as a sum of two differences with zero increments. Consequently
\[
                 F(i-1)+F(i+1)=2F(i)\qquad(1\le i\le5).
\]
This makes \(F\) affine, a contradiction.

\sh{15.2\quad No orientation has an affine large layer}
Choose a largest layer as a representative at height 0 through 3, using axis permutations and reflections. Other large layers must come from the 18,824 masks, subject to this size cap, Section 14 and exact agreement on intersections. Delete all sites forbidden by fixed pairs. In each undecided layer bound a small choice by ten and the row and column capacities. Take the larger of this and the largest compatible large choice. Reject if forced sites exceed this bound or an axis total is below 75.

Tentatively cap every undecided layer at ten. Branch if the upper bounds along an axis then sum to less than 75, or if an undecided layer already contains at least 11 forced points. For a relevant layer the other six upper bounds give its required minimum. Try every feasible large mask and, when allowed, the small option, which imposes only a cap. Any state requiring no further decision counts as unresolved. No node limit was used.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
Largest size&11&12&13&14&Total\\\midrule
Starts&8,340&1,068&100&12&9,520\\
Recursive calls&1,679,283&1,752,073&255,939&44,433&3,731,728\\
Unresolved&0&0&0&0&0\\\bottomrule
\end{tabular}
\end{center}
No non-affine \(f\) survives. By Section 2, \(\dim K_4=4\) and \(\rk M_4=71\). This proves (iv).\markend

\pg{16}{A 74-POINT EXAMPLE}{A rank test on a known configuration}
We return to an arbitrary legal set \(S\) of size \(N\). Difference and pair-sum counts also determine a matrix that can certify rank on a given configuration. This gives a direct comparison between the general bounds and a set known to exist.

\sh{16.1\quad Recovering the matrix from counts}
Let \(R\) contain one row \(e_p+e_q-e_r-e_s\) for each parallelogram, choosing either sign. Then \(\ker R=K_2\). Write \(d_p\) for the number of parallelograms containing \(p\), and \(r_t\) for the number of unordered pairs of distinct points with sum \(t\). For \(H=R^{\top}R\),
\[
       H_{pp}=d_p,\qquad H_{pq}=r_{p+q}-D_{p-q}\quad(p\ne q).
\]
Indeed, opposite vertices have the same sign in a row and adjacent vertices have opposite signs. There are \(r_{p+q}-1\) ways to choose the other diagonal and \(D_{p-q}-1\) ways to translate the side. The endpoint observation in Section 2 ensures four distinct vertices. Each row of \(H\) sums to zero, so the off-diagonal counts also give \(d_p\).

Let \(\Delta_{pp}=\max(1,d_p)\) with all off-diagonal entries zero, and put \(B=I-\Delta^{-1}H\). This matrix is similar to the real symmetric matrix \(I-\Delta^{-1/2}H\Delta^{-1/2}\). The multiplicity of its eigenvalue 1 is exactly \(\dim K_2\), since \(H\) and \(R\) have the same kernel. Every eigenvalue contributes a nonnegative term to an even trace. Hence, for any integer \(j\ge1\),
\begin{equation}
             \rk M_2\ge N-\left\lfloor\operatorname{tr}(B^{2j})\right\rfloor .
\end{equation}

\sh{16.2\quad Nishida's 74 points}
For the configuration of \cit{1}, supplied as \file{rank75/nishida74.txt}, all \(d_p\) are positive. Take \(l\) to be their least common multiple and \(X=lB\). Compute
\[
   P=\tfrac14\sum_p d_p,\qquad
   \operatorname{tr}(B^4)=
        \frac{\sum_{p,q}(X^2)_{pq}(X^2)_{qp}}{l^4}.
\]
The entry for this set in \file{rank75/audit.log} gives the following values.
\begin{center}
\begin{tabular}{@{}rrrr@{}}\toprule
Collinear triples & \(P\) & \(\operatorname{tr}(B^2)\) & \(\operatorname{tr}(B^4)\)\\\midrule
0&2,877&5.653495&4.073716\\\bottomrule
\end{tabular}
\end{center}
The displayed traces are rounded. The integer calculation in \file{audit.py} takes the floor of the exact rational fourth trace, obtaining 4. Equation (6) gives rank at least 70. The four independent affine functions give the reverse inequality.

\panel{\textbf{Proposition 4.} For Nishida's particular 74-point set, \(\rk M_2=70\) and \(K_j=\aff(S)\) for every \(j\ge2\). The second assertion follows by padding.}
It remains open here whether all legal 74-point sets have this property. At 75 points, a proof that \(\operatorname{tr}(B^4)<6\) would already give \(\rk M_2\ge70\), leaving at most one dimension beyond the affine functions. Theorem 1 does not establish that trace inequality.

\pg{17}{COMPUTATIONAL RECORD}{Scope of the evidence and references}
\sh{17.1\quad How to read the computations}
The archive supplies source code, input tables, recorded outputs and a guide. Reduction modulo two bounds rational nullities from above. Any extra freedom is retained or tested further.

\begin{center}\small
\begin{tabular}{@{}p{.21\linewidth}p{.67\linewidth}@{}}\toprule
Claim & Starting points in the evidence archive\\\midrule
Counts & \file{para75/bounds.py} and \file{bounds.log}. Only the four rows of Table 1 are needed.\\[3pt]
Components & \file{link75/local.cpp} supplies planar data to \file{components.cpp}. Each has a corresponding log.\\[3pt]
Coordinate lemma & Under \file{rank75/}, the folders \file{axes}, \file{curvature}, \file{height}, \file{pivot} and \file{cross} cover Sections 6 and 7.\\[3pt]
Pair sums & Under \file{rank75/}, see the local tables in \file{universal}, \file{spectrum} and \file{overlap}, then the three final routes in Table 3.\\[3pt]
Four-term sums & \file{rank75/four/theorem.log} and \file{rank75/linear4/}. The latter includes the integer functions and individual root records.\\[3pt]
Example & The \file{stats} routine in \file{rank75/audit.py} applied to \file{nishida74.txt}.\\\bottomrule
\end{tabular}
\end{center}
A time limit alone gives no exclusion. For the 156 profiles in Section 12.2, \file{relay/check.py} reconciles overlapping routes. The new \file{relay/input_audit.py} compares initial counts against a separate list in \file{universal/high.txt}. For future runs the revised readers require exact input counts. The archive preserves the original readers and distinguishes the new checks from the historical computations.

For four-term sums, \file{linear4/verify.py} checks integer functions, selected sumset claims and coverage of the recorded starts. Checking a ledger cannot establish that the initial catalogue was exhaustive or that every internal branch was pruned correctly.

\sh{17.2\quad Research process}
Brian Yu directed the investigation and selected the research questions. OpenAI's ChatGPT and Codex contributed substantially to the arguments, software, computations, checks and writing. This manuscript draws on the existing project records. The full searches were not rerun for this revision. No independent replication or formal verification is claimed.

\sh{References}
\bib{1}{https://arxiv.org/abs/2612.00585}{N.~Nishida. Computer-verified results on the binary rank of Kronecker powers and on point sets with no three collinear in the \(7\times7\times7\) grid. arXiv 2612.00585 (2026), Proposition 5 and Appendix A.}
\bib{2}{https://hexagonmath.org/2612.09183v1}{B.~Yu. At most 80 points in a \(7\times7\times7\) grid with no three in line. Hexagon 2612.09183v1 (2026).}
\bib{3}{https://doi.org/10.1112/S0025579300015709}{S.~V.~Konyagin and V.~F.~Lev. Combinatorics and linear algebra of Freiman's isomorphism. \emph{Mathematika} \textbf{47} (2000), 39--51.}
\bib{4}{https://github.com/umitkaanusta/no-three-in-cube/blob/bdbff548850e579f5e3124190b2b1d0ad6517272/a7/research/EXPERIMENTS.md}{\"U.~K.~Usta. \emph{No three in cube}. Research log for the seven-point side length, experiment E18. GitHub, revision \texttt{bdbff54} (2026).}
\end{document}